\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,fancyhdr,booktabs,graphicx,hyperref}
\definecolor{ink}{RGB}{23,48,75}
\definecolor{accent}{RGB}{0,99,98}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},pdfsubject={Mathematics research draft initiated by boring},
 pdftitle={The first Hurwitz instability for Karp's polynomials with arbitrary positive shifts}}
\fancypagestyle{opening}{\fancyhead{}}
\newtheorem{thm}{Theorem}

\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\initiator}{\raisebox{-2bp}{\includegraphics[height=12bp]{name.pdf}}}
\newcommand{\ii}{\mathrm i}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\Q}{Q_n^{a,b}}

\DeclareMathSizes{10.95}{10.95}{8}{7}
\DeclareMathSizes{10}{10}{8}{7}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{accent}\textsc{Classical analysis \enspace / \enspace Location of polynomial zeros}}\par
\vspace{6pt}
\noindent{\color{ink}\LARGE\bfseries The first Hurwitz instability for Karp's\\[3pt] polynomials with arbitrary positive shifts\par}
\vspace{6pt}
\noindent{\color{ink}Project initiator \initiator\ (boring)\quad\textbar\quad AI-generated with \textbf{OpenAI Codex}}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\begin{quote}\small
\textbf{Abstract.}
We determine the least index at which Karp's rising-factorial
polynomials can fail Hurwitz stability when both positive shifts
may vary. The answer is $11$. For $n\le10$ we exclude imaginary
zeros by testing a weighted sum of central blocks against a second
sum with three nonzero multipliers. Expanding in successive ratio
differences of the input gives a finite integer certificate. At
$n=11$ the shifts $1,500$ and a symmetric input with six distinct
squared entries give two roots in the open right half-plane.
\end{quote}
\sect{The minimum over the shift parameters}
Write $(z)_k=\prod_{i=0}^{k-1}(z+i)$ and $(z)_0=1$.
Let $n\ge2$, $a,b>0$, and let $f_0,\ldots,f_n$ be nonnegative with
$f_j^2>f_{j-1}f_{j+1}$ for $1\le j<n$. Put $w_j=f_jf_{n-j}$ and set
\begin{align}
 D_k(x)&=\binom nk\big((x+a)_k(x+b)_{n-k}-(x+a+b)_k(x)_{n-k}\big),\notag\\
 \Q(x)&=\sum_{k=0}^{n}w_kD_k(x). \label{def}
\end{align}
A polynomial is Hurwitz stable if every zero has strictly negative real part.

\begin{thm}\label{main}
For every admissible input and every $a,b>0$, the polynomial
$\Q$ is Hurwitz stable for $2\le n\le10$. For $n=11$ and
$(a,b)=(1,500)$ there is a positive strictly log-concave input for
which exactly two zeros, counted with multiplicity, have positive real part.
\end{thm}

\lead{Prior work and scope.}
Karp \cite[Conjecture~2]{K} asked for stability in general.
Eriksson \cite[Theorems~1.2 and 1.3(a)]{E} proved stability up to
$n=7$ and exhibited instability at $n=12$. This left
$8\le n_*\le12$ in \cite[Sec.~6, question~1]{E}.
Theorem~\ref{main} yields $n_*=11$ for the minimum over both shifts
and all admissible inputs. The polynomial at this index has degree nine.
Determining the first failure for each fixed shift pair is a different
question. The unit-shift cases are studied in \cite{U}.

\smallskip
\lead{Guide to the proof.}
The key obstruction is that the positive combinations allowed by
log-concavity are constrained. Treating their coefficients as
independent would lose the order of successive ratios. We retain this
order by using their differences as variables. The proof requires
finite arithmetic only for explicit polynomial signs and for a
single Routh array. All data and code for those checks are included.

\newpage
\sect{Central blocks and a path to stability}
Put $m=\lfloor n/2\rfloor$ and
\[
 B_j(x)=\frac{1}{ab}\sum_{k=j}^{n-j}D_k(x)
 \quad(1\le j\le m),\qquad
 d_j=\frac{w_j-w_{j-1}}{w_1}.
\]
All interior $f_j$ are positive. Multiplying the strict log-concavity
inequalities at reflected indices shows that $w$ is strictly log-concave.
Its symmetry gives $w_0<w_1<\cdots<w_m$ by comparing consecutive
ratios on its positive support. Thus $d_j>0$, including when $w_0=0$.
Vandermonde's convolution gives $\sum_kD_k=0$. Expanding each weight
as $w_0+w_1\sum_{j=1}^{\min(k,n-k)}d_j$ now gives
\begin{equation}\label{sum}
 p(x):=\frac{\Q(x)}{ab w_1}=\sum_{j=1}^m d_jB_j(x).
\end{equation}
This central-block decomposition is also used in \cite[Lemma~2.1]{E}.
The blocks are symmetric in $a,b$, so we take $0<a\le b$.

\lead{Elementary block checks.}
For $2\le n\le11$ the $B_j$ are polynomials in $x,a,b$ with
nonnegative integer coefficients, positive constant coefficient and
total degree $n-2$. The coefficient of $x^{n-2}$ is
$n\binom{n-1}{j-1}(n-2j+1)$. The appendix checks these finite facts
directly by expanding the two products in \eqref{def}. It accumulates
the negative of the omitted outer pairs, checks divisibility by $ab$,
and verifies the zero full sum. In particular $p(0)>0$ and the degree
of $p$ stays fixed. For $n=2,3$ the result follows immediately.

\lead{An example.}
For $n=4$ and $S=a+b$, the two blocks read
\begin{align*}
 B_1&=12x^2+12(S+3)x+4S^2-2ab+18S+22,\\
 B_2&=12x^2+12(S+1)x+6ab+6S+6.
\end{align*}
In particular the central term at $k=2$ is taken only once.
These formulas also give a small check on the sign convention below.

\lead{Why excluding the imaginary axis suffices.}
For $0<s\le1$ replace the two shifts by $1+s(a-1)$ and $1+s(b-1)$.
Replace each interior $f_j$ by $f_j^s$ and each endpoint by
$s f_j^s$, keeping zero endpoints zero. Raising the strict inequalities
to the power $s$ and reducing the two endpoints preserves strict
log-concavity. At $s=0$ take the continuous limit, with endpoints
zero and interior entries one. Then only $d_1=1$ survives and
\[
 p(x)=B_1(x)=(x)_n+(x+2)_n-2(x+1)_n
          =n(n-1)(x+2)_{n-2}.
\]
The last identity follows by two forward differences. This polynomial
is stable. Along the compact path the leading coefficient is continuous
and strictly positive. By continuity of the roots, stability persists
if $p(\ii y)\ne0$ for every $y>0$ at every $s>0$. Conjugation gives
the other half of the imaginary axis.

\newpage
\sect{A quadratic test at a putative imaginary zero}
For $y>0$ use the real alternating form
\[
 [P,R]=\frac{\im(P(\ii y)\overline{R(\ii y)})}{y},
 \qquad C_{ij}=[B_i,B_j]\quad(i>j).
\]
For $B_i=\sum_\ell b_{i\ell}x^\ell$ its exact expansion is
\begin{equation}\label{cross}
 C_{ij}=\sum_{\ell+q=2k+1}(-1)^{q+k} b_{i\ell}b_{jq}\,y^{2k},
\end{equation}
where the sum runs over all nonnegative $\ell,q,k$ satisfying the
displayed constraint. If $p(\ii y)=0$ in \eqref{sum}, every bracket
with that polynomial vanishes.

\lead{First test.}
For $4\le n\le7$, the expansion \eqref{cross} of each $C_{i1}$
is nonzero with nonnegative coefficients in $a,b,y^2$. Hence
$[p,B_1]=\sum_{i=2}^m d_iC_{i1}>0$. For $8\le n\le10$ this test
still works when $a\ge b/2$ by the certificate in Section~4.

For instance the two blocks at $n=4$ give
\[
 C_{21}/48=6y^2+(a+b+4)(a^2+b^2)+3ab+4(a+b)+1 .
\]
To see where the first test runs into difficulty, take $n=8$, fix
$a=1$, set $y=b\sqrt{T}$ and let $b$ tend to infinity. Formula
\eqref{cross} gives
\[
 \lim_{b\to\infty} b^{-11} C_{41}
 =2240T(-1+3T+14T^2+14T^3),
\]
which is negative at $T=1/16$ and positive at $T=1$.

\lead{Second test.}
Suppose $8\le n\le10$ and $a\le b/2$. For $2\le j\le m$ put
$q_j=w_j/w_{j-1}$ and set $q_{m+1}=1$. The differences
$r_j=q_j-q_{j+1}$ are strictly positive. With $W_j=w_j/w_1$,
\begin{equation}\label{r}
 W_1=1,\quad W_j=W_{j-1}\Big(1+\sum_{k=j}^m r_k\Big),\qquad
 d_j=W_{j-1}\sum_{k=j}^m r_k \quad (j\ge2).
\end{equation}
Write $T=y^2/b^2$. Truncate the following rows to length $m$:
\[
 g=\begin{cases}
 (8,5,2,0,0),&0<T\le1/16,\\
 (10,5,2,0,0),&T\ge1/16.
 \end{cases}
\]
Either choice works at equality. We use the quadratic expression
\begin{equation}\label{quad}
 F=[p,\textstyle\sum_jg_jd_j B_j]
   =\sum_{i>j}(g_j-g_i)d_id_j C_{ij}.
\end{equation}
The reason for a second test is that an individual $C_{i1}$ can change
sign. The products $d_id_j$ in \eqref{quad} allow cancellations after
imposing the ratio order via \eqref{r}. Moreover $F$ is affine in
$d_1\in(0,1]$ when $r_2,\ldots,r_m$ are fixed. It suffices to check
$F|_{d_1=0}\ge0$ and $F|_{d_1=1}>0$. The value $d_1=0$ is used
only for interpolation, so it does not need to arise from an admissible
input.

\newpage
\sect{A finite certificate on the two shift regions}
Use $U,V\ge0$, $b=2U+V$ and $y^2=b^2T$. Set $a=U+V$ on the
region $a\ge b/2$ and $a=U$ on $a\le b/2$. These substitutions cover
the regions since $U=b-a,V=2a-b$ in the first and $U=a,V=b-2a$ in
the second. For each of the following tests collect powers of $U,V$
and, when present, $r_2,\ldots,r_m$. Each coefficient is a polynomial
$P(T)$ of degree at most $n-3$.
Indeed the largest odd sum of two exponents bounded by $n-2$ is
$2n-5$. More explicitly, each term $c\,a^i b^j y^{2k}$ contributes
\[
 c\,T^k(U+\epsilon V)^i(2U+V)^{j+2k},
\]
where $\epsilon=1$ in test A and $\epsilon=0$ in B and C.
Only nonnegative powers of the auxiliary variables occur.

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}llll@{}}
\toprule
Test & Expressions & Region & Interval endpoints for $T$\\
\midrule
A & all $C_{i1}$, $i>1$ & $a\ge b/2$ & $0,\ 1/4,\ \infty$\\
B & \eqref{quad} at $d_1=0,1$, $g_1=8$ & $a\le b/2$ & $0,\ 1/32,\ 1/16$\\
C & \eqref{quad} at $d_1=0,1$, $g_1=10$ & $a\le b/2$ & $1/16,\ 1/4,\ \infty$\\
\bottomrule
\end{tabular}
\end{center}
\noindent For every nonzero coefficient group the following test succeeds.
If all coefficients are nonnegative there is nothing to do. Otherwise
take consecutive endpoints $A/B,C/D$ in the indicated row, writing
$\infty=1/0$. For $P=\sum_{k=0}^{h}p_kT^k$, expand
\begin{equation}\label{mob}
 \sum_{k=0}^h p_k(A+Cz)^k(B+Dz)^{h-k}.
\end{equation}
Every coefficient is nonnegative. Indeed, the appendix computes
the coefficient of $z^\ell$ by summing
$p_k\binom ki\binom{h-k}j A^{k-i}C^i B^{h-k-j}D^j$
over $k$ and $i+j=\ell$, with valid binomial indices.
As $z$ runs from zero to infinity, $(A+Cz)/(B+Dz)$ sweeps the
interval, including any finite right endpoint by continuity.
Here are the numbers of nonzero groups and, in parentheses, groups
requiring \eqref{mob}, counted separately for each test and endpoint
choice of $d_1$ before pooling the counts.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & A & B & C\\
\midrule
8  & 234 (0) & 5\,694 (144) & 5\,694 (144)\\
9  & 315 (0) & 7\,665 (168) & 7\,665 (168)\\
10 & 544 (31) & 39\,168 (823) & 39\,168 (825)\\
\bottomrule
\end{tabular}
\end{center}
\lead{Strictness.}
The coefficient of $U^0V^0$ in $C_{21}$ is a positive constant
in all three cases. For A, $d_2>0$ thus gives $[p,B_1]>0$.
For B and C at $d_1=1$, the monomial $r_2$ alone has coefficient
$(g_1-g_2)C_{21}$ before collecting $U,V$, by \eqref{r}. Since
$r_2>0$, this gives strict positivity. Affine interpolation in $d_1$
completes the second test. This excludes every imaginary zero needed
in Section~2 and proves the lower bound.

\newpage
\sect{An exact witness at index eleven}
Take $a=1$, $b=500$ and the symmetric positive input
\[
 f_j=\sqrt{v_{\min(j,11-j)}},\qquad
 (v_0,\ldots,v_5)=(1,500,541,585,632,682).
\]
The first four internal differences $v_j^2-v_{j-1}v_{j+1}$
are $249459,181,313,454$ respectively. The two adjacent maxima
are strictly larger than their outer neighbours. Taking square roots
therefore gives the required strict log-concavity.
Since $w_j=f_j^2$, the coefficients of $Q_{11}^{1,500}/5500$ in
\emph{ascending} order are the integers
\begin{align*}
 (&1088891545887920426921398080,\ 23340300653058918967170288,\\
  &240913522898221320339300,\ 1631991112388916000040,\\
  &8216332359457423005,\ 31109680972356882,\ 83404327356630,\\
  &145179440760,\ 145303785,\ 63710).
\end{align*}
Place the descending odd-degree coefficients in row $A$ and the
descending even-degree coefficients in row $B$. The next Routh row
has entries $A_{j+1}-(A_0/B_0)B_{j+1}$ with zero padding.
Iterating in exact fractions gives the first-column signs
\[
 +\quad+\quad+\quad+\quad+\quad+\quad+\quad+\quad-\quad+ .
\]
No pivot vanishes. The Routh criterion gives two open right-half-plane
zeros. This completes Theorem~\ref{main}. For orientation only, the
unstable pair is approximately $2.48444\pm214.33118\,\ii$.

\lead{Verification and attribution.}
The appendix is a standalone standard-library verifier. The companion
file \texttt{audit.py} recomputes the central sums with SymPy, counts
real roots of the mixed-sign groups after removing endpoint factors,
and checks the witness by Hurwitz determinants. Both programs and the
argument were developed by OpenAI Codex. \initiator\ (boring) initiated
the project. The manuscript has not had independent human review or
formal verification.

\newpage
\section*{\color{ink}Appendix A. Building the central blocks}
Concatenate the three listings in order and run with Python 3.9 or later. The keys in a block record exponents of $x,a,b$. The bracket keys record exponents of $y^2,a,b$.
\begingroup\fontsize{9.8pt}{10.9pt}\selectfont
\begin{verbatim}
"""Integer certificate for the first unstable index. Python 3.9+."""
from collections import defaultdict
from fractions import Fraction
from math import comb

def check(ok):
    if not ok:
        raise ArithmeticError("certificate failed")

def term(n,k,u,v):
    p = {(0,0,0): comb(n,k)}
    for length,(A,B) in [(k,u),(n-k,v)]:
        for h in range(length):
            q = defaultdict(int)
            for (i,j,l),z in p.items():
                q[i+1,j,l] += z
                if A: q[i,j+1,l] += z
                if B: q[i,j,l+1] += z
                if h: q[i,j,l] += h*z
            p = q
    return p

def blocks(n):
    p,B = defaultdict(int),{}
    for j in range(n//2+1):
        for k in {j,n-j}:
            for sign,u,v in [(1,(0,0),(1,1)),(-1,(1,0),(0,1))]:
                for key,c in term(n,k,u,v).items():
                    p[key] += sign*c
        if j == n//2: break
        d = {(i,a-1,b-1):c for (i,a,b),c in p.items() if c}
        check(all(min(i,a,b)>=0 and i+a+b<=n-2 and c>0
                  for (i,a,b),c in d.items()))
        check(d[0,0,0]>0 and d[n-2,0,0]==n*comb(n-1,j)*(n-2*j-1))
        B[j+1] = d
    check(not any(p.values()))
    return B

def bracket(p,q):
    r = defaultdict(int)
    for (i,a,b),c in p.items():
        for (j,u,v),e in q.items():
            if (i+j)%2:
                k = (i+j)//2
                r[k,a+u,b+v] += (-1)**(j+k)*c*e
    return {key:c for key,c in r.items() if c}
\end{verbatim}
\endgroup
\newpage
\section*{\color{ink}Appendix B. Expanding and testing coefficients}
In \texttt{mul} a sorted tuple lists the indices of the ratio differences in a monomial. The empty tuple represents one.
\begingroup\fontsize{9.8pt}{10.35pt}\selectfont
\begin{verbatim}
def transform(P,high):
    # a=U+high*V, b=2U+V and y^2=b^2*T
    r = defaultdict(int)
    for (k,a,b),c in P.items():
        h = b+2*k
        for j in range(a+1 if high else 1):
            for i in range(h+1):
                r[a-j+i,j+h-i,k] += c*comb(a,j)*comb(h,i)*2**i
    return {key:c for key,c in r.items() if c}

def mul(p,q):
    d = defaultdict(int)
    for i,u in p.items():
        for j,v in q.items():
            d[tuple(sorted(i+j))] += u*v
    return d

def rows(m,g):
    for end in [0,1]:
        D,w = {1:{():end}},{():1}
        for j in range(2,m+1):
            D[j] = mul(w,{(k,):1 for k in range(j,m+1)})
            w = {k:w.get(k,0)+D[j].get(k,0) for k in w.keys()|D[j].keys()}
        H = {(i,j):mul(D[i],D[j]) for i in D for j in D if i>j}
        for e in set().union(*(p.keys() for p in H.values())):
            yield {(i,j):(g[j-1]-g[i-1])*p.get(e,0) for (i,j),p in H.items()}

def interval(p,left,right):
    if min(p.values())>=0: return
    d = max(p)
    A,B = left
    C,D = right
    q = [0]*(d+1)
    for k,v in p.items():
        for i in range(k+1):
            for j in range(d-k+1):
                q[i+j] += (v*comb(k,i)*comb(d-k,j)*A**(k-i)*C**i
                            * B**(d-k-j)*D**j)
    check(min(q)>=0)

def test(mat,weights,knots):
    count = mixed = 0
    for row in weights:
        groups = defaultdict(lambda:defaultdict(int))
        for key,s in row.items():
            if s:
                for (a,b,k),v in mat[key].items():
                    groups[a,b][k] += s*v
        for p in groups.values():
            if not any(p.values()): continue
            count += 1
            if min(p.values())<0:
                mixed += 1
                for left,right in zip(knots,knots[1:]):
                    interval(p,left,right)
    return count,mixed
\end{verbatim}
\endgroup
\newpage
\section*{\color{ink}Appendix C. Running the tests and the witness}
Each printed pair gives the number of nonzero groups and the number requiring the interval test. The witness uses the same block expansion, with integer weights.
\begingroup\fontsize{9.8pt}{11.2pt}\selectfont
\begin{verbatim}
def lower(n):
    B = blocks(n)
    C = {(i,j):bracket(B[i],B[j]) for i in B for j in B if i>j}
    if n<=7:
        for i in range(2,len(B)+1): check(min(C[i,1].values())>0)
        print("n =",n,"small case passed")
        return
    high = {ij:transform(C[ij],1) for ij in C if ij[1]==1}
    low = {ij:transform(C[ij],0) for ij in C}
    check(min(high[2,1][0,0,0],low[2,1][0,0,0])>0)
    knots = [(0,1),(1,32),(1,16),(1,4),(1,0)]
    h = test(high,[{ij:1} for ij in high],[(0,1),(1,4),(1,0)])
    s = test(low,rows(len(B),[8,5,2,0,0]),knots[:3])
    l = test(low,rows(len(B),[10,5,2,0,0]),knots[2:])
    print("n =",n,"(groups, mixed):",h,s,l)

def witness():
    w = [1,500,541,585,632,682]
    v = w+w[::-1]
    check(all(v[i]**2>v[i-1]*v[i+1] for i in range(1,11)))
    p = [0]*10
    for j,Q in blocks(11).items():
        for (k,a,b),c in Q.items(): p[k] += (w[j]-w[j-1])*c*500**b
    check(all(x>0 and x%11==0 for x in p))
    print("Q/5500, ascending:",[x//11 for x in p])
    a,b = p[::-2],p[-2::-2]
    signs = []
    for i in range(10):
        check(a[0]!=0)
        signs.append("+" if a[0]>0 else "-")
        if i<9:
            r = Fraction(a[0],b[0])
            a,b = b,[x-r*y for x,y in zip(a[1:],b[1:])]+[0]
    print("Routh signs:","".join(signs))
    check("".join(signs)=="++++++++-+")

if __name__=="__main__":
    for n in range(2,11): lower(n)
    witness()
    print("PASS")
\end{verbatim}
\endgroup
\end{document}